\documentclass[11pt,letterpaper]{article}

\usepackage[margin=0.86in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{okgreen}{RGB}{27,120,55}
\definecolor{okgreenfill}{RGB}{217,240,211}
\definecolor{failred}{RGB}{190,30,45}
\definecolor{failredfill}{RGB}{252,216,216}
\definecolor{opengrey}{RGB}{120,120,125}
\definecolor{opengreyfill}{RGB}{232,232,235}
\definecolor{accentblue}{RGB}{30,90,160}
\definecolor{accentbluefill}{RGB}{220,235,250}
\definecolor{accentamber}{RGB}{180,105,15}
\definecolor{accentamberfill}{RGB}{254,240,210}
\definecolor{accentpurple}{RGB}{110,55,155}
\definecolor{accentpurplefill}{RGB}{236,225,250}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={Unbounded Integers Preserve Conic Hierarchies and Direct Polyhedral Bounds},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\title{\Large\bfseries Unbounded Integers Preserve Conic Hierarchies\\ and Direct Polyhedral Bounds}
\author{Dave Goel}
\date{}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}
\maketitle
\thispagestyle{empty}
\vspace{-22pt}
\begin{center}
\small \href{https://doi.org/10.5281/zenodo.24716511}{December 1, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/EBXRO.AGOYO}{mathpreprints.org/EBXRO.AGOYO}
\end{center}

\begin{abstract}
Continuous conic extended formulations obey a strict hierarchy from linear programming ($\mathrm{LP}$) through second-order cone ($\mathrm{SOCP}$) and semidefinite ($\mathrm{PSD}$) lifts to general convex sets ($\mathrm{CONVEX}$). An $f$-inequality continuous $\mathrm{LP}$ lift projects to a polyhedron with at most $\binom{f}{\lfloor f/2\rfloor}$ facets, and Ben-Tal and Nemirovski proved that $\Theta(n\log(1/\varepsilon))$ inequalities are both necessary and sufficient to $(1 + \varepsilon)$-approximate the Euclidean ball $B_2^n$ without integers. We know of no earlier answer to whether allowing finitely many \emph{unbounded} integer variables $\mathbf{y} \in \Z^k$ in a mixed-integer program (MIP) with arbitrary real data can collapse the conic hierarchy, or beat the continuous facet bound in a \emph{direct} representation $K = \bigcup_{\mathbf{y}} Q_{\mathbf{y}}$ (where the union of the linear system's $\mathbf{y}$-fibers $Q_{\mathbf{y}}$ equals $K$ itself, without taking an outer convex hull).

We answer both questions in the negative. First, finitely many unbounded integer variables preserve the strict four-way hierarchy $\mathrm{MIP\text{-}LP} \subsetneq \mathrm{MIP\text{-}SOCP} \subsetneq \mathrm{MIP\text{-}PSD} \subsetneq \mathrm{MIP\text{-}CONVEX}$, witnessed by explicit compact convex sets: the unit disk $D_2$, the $3 \times 3$ density-matrix spectrahedron $\mathcal{S}_3$, and the truncated exponential epigraph $K_{\exp}$. Even at the top tier, for every $n \ge 2$ and $\delta \in (0, 1/16)$, $\delta$-Hausdorff approximation of the unit sphere $S^{n-1}$ by any unbounded-integer mixed-integer convex set requires $\Omega(n\log(1/\delta))$ integer variables. Second, every compact convex body $K$ directly represented by an $f$-inequality unbounded-integer $\mathrm{MIP\text{-}LP}$---with arbitrarily many integer and continuous auxiliary variables---collapses back to the continuous facet ceiling: $K$ is a polytope with at most $\binom{f}{\lfloor f/2\rfloor}$ facets. Thus $(1 + \varepsilon)$-approximating $B_2^n$ requires $f > \frac{n - 1}{2}\log_2(\frac{1}{2\varepsilon}) + 1$ inequalities---the order Ben-Tal and Nemirovski proved necessary and sufficient without integers---and every $\ell_p$-ball $B_p^n$ ($1 < p < \infty$) requires $f = \Omega_p(n\log(1/\varepsilon))$.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_unbounded-integers-conic-mip/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-01, 12:03 UTC} --- v1.01: \href{https://doi.org/10.5281/zenodo.24716511}{doi:10.5281/zenodo.24716511} (latest \href{https://doi.org/10.5281/zenodo.24716510}{24716510}) $\cdot$ \href{https://hexagonmath.org/2612.00099}{Hexagon 2612.00099}
\item \textbf{2026-12-02, 02:59 UTC} --- v2.00: \href{https://doi.org/10.5281/zenodo.24736170}{doi:10.5281/zenodo.24736170} $\cdot$ \href{https://github.com/david44hello/paper_unbounded-integers-conic-mip/tree/v2.00}{GitHub v2.00}
\item \textbf{2026-12-20, 17:40 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25457732}{doi:10.5281/zenodo.25457732} $\cdot$ \href{https://github.com/david44hello/paper_unbounded-integers-conic-mip/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 04:35 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25551808}{doi:10.5281/zenodo.25551808} $\cdot$ \href{https://github.com/david44hello/paper_unbounded-integers-conic-mip/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright Lean~4 source: \url{https://github.com/david44hello/paper_unbounded-integers-conic-mip/tree/v2.00/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32; Palomar entry \texttt{PALOMAR-2026-12-03-000061} v1 at \url{https://palomar-registry.org/entry?id=PALOMAR-2026-12-03-000061&version=1} registers 11 selected statements, covering~Theorems~3.1 and~4.2, the sphere non-representability corollary, Lemma~4.1, and the outer-convex-hull remark of~Section~5, on tag \url{https://github.com/david44hello/paper_unbounded-integers-conic-mip/tree/v2.02/lean} ). All 35 checked statements (Theorems~3.1 and~4.2, the sphere non-representability corollary, Lemma~4.1, the outer-convex-hull remark of~Section~5, and selected supporting statements from~Sections~3--5) are proved unconditionally using only Lean's three standard axioms.}
\setcounter{footnote}{2}

\begin{figure}[t]
\centering
\resizebox{0.85\textwidth}{!}{%
\begin{tikzpicture}[
  font=\footnotesize,
  panel/.style={draw=black!35, rounded corners=6pt, fill=white, inner sep=0pt},
  hdr/.style={font=\small\bfseries, anchor=west},
  beforebox/.style={draw=opengrey, fill=opengreyfill, rounded corners=3.5pt, inner sep=5pt, align=left, font=\footnotesize\raggedright},
  afterbox/.style={draw=okgreen, fill=okgreenfill, rounded corners=3.5pt, inner sep=5pt, align=left, font=\footnotesize\raggedright},
  arr/.style={-{Stealth[length=2.8mm]}, very thick, accentblue}
]

\draw[panel] (0.0, 0.0) rectangle (9.6, 12.60);
\node[hdr] at (0.35, 12.15) {(a) Conic MIP Hierarchy ($B = \infty$, Thm.~\ref*{thm:four-way-mip})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (0.35, 11.54) {BEFORE ($k = 0$~\cite{BT01,GPT13,Faw19,Tar51}; MIP~\cite{Mey74,Jer87,LVZ22}):};
\node[beforebox, text width=8.55cm, anchor=north] at (4.80, 11.28) {
  \textbf{Known:} Without integers ($k = 0$), $\mathrm{LP} \subsetneq \mathrm{SOCP} \subsetneq \mathrm{PSD} \subsetneq \mathrm{CONVEX}$. Rational compact MILPs reduce to finite polytope unions~\cite{Jer87,Mey74}. That $D_2 \notin \mathrm{MIP\text{-}LP}_{B=\infty}$ is elementary; for $n \ge 2$, $S^{n-1} \notin \mathrm{MIP\text{-}CONVEX}_{B=\infty}$ follows from~\cite[Lem.~4.1]{LVZ22}.\\[2pt]
  \textbf{Unknown:} Do finitely many \textbf{unbounded integers} (real data) collapse $\mathrm{PSD}$ to $\mathrm{SOCP}$, or $\mathrm{CONVEX}$ to $\mathrm{PSD}$, on compact convex bodies, or evade $\Omega(n\log\frac{1}{\delta})$ integer variables on $S^{n-1}$?
};

\draw[arr] (4.80, 7.66) -- (4.80, 7.08);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (0.35, 6.76) {AFTER (Strict $4$-Way Chain \& $S^{n-1}$ Packing):};

\node[draw=okgreen, fill=okgreenfill, thick, rounded corners=2.5pt, font=\scriptsize\bfseries, inner sep=3pt] at (1.18, 6.02) {$\mathrm{MIP\text{-}LP}$};
\node[draw=accentblue, fill=accentbluefill, thick, rounded corners=2.5pt, font=\scriptsize\bfseries, inner sep=3pt] at (3.44, 6.02) {$\mathrm{MIP\text{-}SOCP}$};
\node[draw=accentpurple, fill=accentpurplefill, thick, rounded corners=2.5pt, font=\scriptsize\bfseries, inner sep=3pt] at (5.84, 6.02) {$\mathrm{MIP\text{-}PSD}$};
\node[draw=accentamber, fill=accentamberfill, thick, rounded corners=2.5pt, font=\scriptsize\bfseries, inner sep=3pt] at (8.34, 6.02) {$\mathrm{MIP\text{-}CONVEX}$};
\node[font=\footnotesize\bfseries] at (2.28, 6.02) {$\subsetneq$};
\node[font=\footnotesize\bfseries] at (4.68, 6.02) {$\subsetneq$};
\node[font=\footnotesize\bfseries] at (7.00, 6.02) {$\subsetneq$};
\node[font=\scriptsize\bfseries, text=failred!85!black] at (2.28, 5.48) {$D_2$};
\node[font=\scriptsize\bfseries, text=failred!85!black] at (4.68, 5.48) {$\mathcal{S}_3$};
\node[font=\scriptsize\bfseries, text=failred!85!black] at (7.00, 5.48) {$K_{\exp}$};

\node[afterbox, text width=8.55cm, anchor=north] at (4.80, 5.06) {
  \textbf{Strict separation on compact convex bodies (Thm.~\ref*{thm:four-way-mip}(a)):}
  \begin{itemize}[leftmargin=1.3em,itemsep=2pt,topsep=2pt]
    \item Unit disk $D_2 \in \mathrm{SOCP} \setminus \mathrm{MIP\text{-}LP}_{B=\infty}$ (elementary);
    \item $3 \times 3$ spectrahedron $\mathcal{S}_3 \in \mathrm{PSD} \setminus \mathrm{MIP\text{-}SOCP}_{B=\infty}$;
    \item Truncated exponential epigraph $K_{\exp} \in \mathrm{CONVEX} \setminus \mathrm{MIP\text{-}PSD}_{B=\infty}$.
  \end{itemize}
  \vspace{2pt}
  \textbf{Sphere approximation barrier ($n \ge 2$, $\delta \in (0, 1/16)$, Thm.~\ref*{thm:four-way-mip}(b)):}\\[1pt]
  Every $\mathrm{MIP\text{-}CONVEX}_{B=\infty}$ $\delta$-approximation of $S^{n-1}$ needs $k \ge \max\!\bigl((1 - H_2(4\delta))n,\; \frac{n-1}{2}\log_2(1/\delta) - (3n - 2)\bigr)$ integer variables.
};

\draw[panel] (10.1, 0.0) rectangle (19.7, 12.60);
\node[hdr] at (10.45, 12.15) {(b) Direct $\mathrm{MIP\text{-}LP}$ Polytopality ($B = \infty$, Thm.~\ref*{thm:miplp-collapse})};

\node[anchor=west, font=\footnotesize\bfseries, text=black!75] at (10.45, 11.54) {BEFORE (Continuous $k = 0$ lifts~\cite{Bal79,BN01,Zie95}):};
\node[beforebox, text width=8.55cm, anchor=north] at (14.90, 11.28) {
  \textbf{Known ($k = 0$):} Without integers, an $f$-inequality LP lift projects to a polyhedron with $\le \binom{f}{\lfloor f/2\rfloor}$ facets; on $B_2^n$, $O(n\log\frac{1}{\varepsilon})$ inequalities suffice and $\Omega(n\log\frac{1}{\varepsilon})$ are required~\cite[Prop.~3.1]{BN01}.\\[2pt]
  \textbf{Unknown:} Can arbitrarily many unbounded integers $k$ (real data) in a \emph{direct} union $K = \bigcup_{\mathbf{y}} Q_{\mathbf{y}}$ break this facet ceiling or beat $\Omega(n\log\frac{1}{\varepsilon})$ on $B_2^n$ or $B_p^n$?
};

\draw[arr] (14.90, 7.66) -- (14.90, 7.08);

\node[anchor=west, font=\footnotesize\bfseries, text=okgreen!80!black] at (10.45, 6.76) {AFTER (Collapse Back to the $k = 0$ Facet Ceiling):};

\draw[fill=okgreenfill, draw=okgreen, thick, rounded corners=2.5pt] (10.50, 5.48) rectangle (14.70, 6.46);
\node[font=\scriptsize\bfseries, align=center, text=okgreen!85!black] at (12.60, 5.97) {Facet Ceiling\\[-1pt]$F(K) \le \binom{f}{\lfloor f/2 \rfloor} < 2^f$};

\draw[fill=failredfill, draw=failred, thick, rounded corners=2.5pt] (15.00, 5.48) rectangle (19.30, 6.46);
\node[font=\scriptsize\bfseries, align=center, text=failred!85!black] at (17.15, 5.97) {Independent of $k, s_{\mathrm{cont}}$\\[-1pt]Direct $B_2^n$ rate unchanged};

\node[afterbox, text width=8.55cm, anchor=north] at (14.90, 5.06) {
  \textbf{All-dimension collapse to polytopes (Lem.~\ref*{lem:sperner-fibers}, Thm.~\ref*{thm:miplp-collapse}):}
  \begin{itemize}[leftmargin=1.3em,itemsep=2pt,topsep=2pt]
    \item \textbf{Shared normals:} Every integer fiber draws from the same $\le \binom{f}{\lfloor f/2\rfloor}$ facet normals, forcing $K$ itself to be a polytope with $\le \binom{f}{\lfloor f/2\rfloor}$ facets;
    \item \textbf{Regular $N$-gon:} direct representation needs $f > \log_2 N$;
    \item \textbf{Euclidean ball $B_2^n$ ($\varepsilon \in (0,1)$):} $f > \frac{n-1}{2}\log_2\frac{1}{2\varepsilon} + 1$, preserving the $k = 0$ order of~\cite[Prop.~3.1]{BN01};
    \item \textbf{All $\ell_p$-balls $B_p^n$ ($1 < p < \infty$):} $f = \Omega_p(n\log\frac{1}{\varepsilon})$ for small $\varepsilon$.
  \end{itemize}
};

\end{tikzpicture}%
}
\caption{\textbf{Before-and-after overview of our two main results on unbounded-integer ($B = \infty$) conic MIP extended formulations.} Grey boxes summarize the prior state; green boxes summarize our proved results; red highlights proved impossibility barriers and explicit separating witnesses ($D_2$, $\mathcal{S}_3$, $K_{\exp}$). Panel~(a): strict four-way conic separation at $B = \infty$ (with arbitrary real data) and quantitative Hausdorff lower bounds on $S^{n-1}$ (Theorem~\ref{thm:four-way-mip}). Panel~(b): direct $\mathrm{MIP\text{-}LP}$ collapse back to the $k = 0$ Sperner facet ceiling ($F \le \binom{f}{\lfloor f/2\rfloor}$, independent of $k$ and $s_{\mathrm{cont}}$) and $\Omega_p(n\log(1/\varepsilon))$ lower bounds on $B_2^n$ and all $B_p^n$ ($1 < p < \infty$; Lemma~\ref{lem:sperner-fibers} and Theorem~\ref{thm:miplp-collapse}).}
\label{fig:before-after}
\end{figure}

\section{Introduction}\label{sec:intro}

Extended formulations represent $S \subseteq \R^n$ as the linear projection of a slice of a standard convex cone: nonnegative orthants ($\mathrm{LP}$), Lorentz-cone products ($\mathrm{SOCP}$), or positive semidefinite cones ($\mathrm{PSD}$). Without integers, Ben-Tal and Nemirovski~\cite{BN01} showed that $\Theta(n\log(1/\varepsilon))$ linear inequalities are both sufficient and necessary~\cite[Proposition~3.1]{BN01} to $(1 + \varepsilon)$-approximate $B_2^n$; Gouveia, Parrilo, and Thomas~\cite{GPT13} characterized conic lifts by factorizations of slack matrices; Fiorini, Massar, Pokutta, Tiwary, and de Wolf~\cite{FMP+15} and Rothvo\ss~\cite{Rot17} proved exponential $\mathrm{LP}$ extension-complexity lower bounds for combinatorial polytopes (2023 G\"odel Prize); and Fawzi~\cite{Faw19} proved that $\mathbb{S}_+^3$ admits no continuous $\mathrm{SOCP}$ lift.

Adding discrete variables yields mixed-integer conic programming ($\mathrm{MIP\text{-}LP}$, $\mathrm{MIP\text{-}SOCP}$, $\mathrm{MIP\text{-}PSD}$, $\mathrm{MIP\text{-}CONVEX}$). Under \emph{rational} data, compact MILP sets reduce to bounded integers and finite unions of rational polytopes (Meyer~\cite{Mey74}, Jeroslow~\cite{Jer87}; see also Lubin, Vielma, and Zadik~\cite[Theorem~1.1, Proposition~5.4]{LVZ22}, who showed that under their rationality condition compact sets need no unbounded integers and introduced a parity-midpoint obstruction on $\Z^k / 2\Z^k$). With \emph{arbitrary real} data and unbounded integer variables $\mathbf{y} \in \Z^k$ (no bound on $|y_i|$ is imposed; we mark this with the subscript $B = \infty$, distinct from the norm balls $B_p^n$), countably many distinct fibers can arise, prompting two questions for which we know of no earlier answer:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Does the conic hierarchy survive unbounded integers?} Can finitely many unbounded integer variables collapse $\mathrm{MIP\text{-}PSD}_{B=\infty}$ to $\mathrm{MIP\text{-}SOCP}_{B=\infty}$, or $\mathrm{MIP\text{-}CONVEX}_{B=\infty}$ to $\mathrm{MIP\text{-}PSD}_{B=\infty}$, on compact convex bodies? And how many integer variables are needed to $\delta$-approximate $S^{n-1}$ in Hausdorff distance?
  \item \emph{Can unbounded integers break the continuous linear facet ceiling?} In a \emph{direct} representation $K = \bigcup_{\mathbf{y} \in \Z^k} Q_{\mathbf{y}}$ (the union itself equals $K$, without taking an outer convex hull $\operatorname{conv}(\bigcup_{\mathbf{y}} Q_{\mathbf{y}})$), can arbitrarily many unbounded integer variables $k$ and continuous variables $s_{\mathrm{cont}}$ let an $f$-inequality real-data $\mathrm{MIP\text{-}LP}$ exceed the $k = 0$ Sperner ceiling $\binom{f}{\lfloor f/2\rfloor}$ or beat $\Omega(n\log(1/\varepsilon))$ on $B_2^n$ and $B_p^n$?
\end{enumerate}

\subsection{Summary of main results}\label{subsec:summary}

Theorem~\ref{thm:four-way-mip} shows that with any finite number of unbounded integer variables and real data, $\mathrm{LP}$, $\mathrm{SOCP}$, $\mathrm{PSD}$, and general convex formulations remain strictly separated on compact convex bodies, and $\delta$-approximating $S^{n-1}$ requires $\Omega(n\log(1/\delta))$ integer variables. Theorem~\ref{thm:miplp-collapse} shows that whenever the union of integer fibers of an $f$-inequality linear lift equals a compact convex body $K$, then $K$ is a polytope with no more facets than $f$ inequalities allow without integers, preserving Ben-Tal and Nemirovski's $\Omega(n\log(1/\varepsilon))$ lower bound on $B_2^n$ and giving $\Omega_p(n\log(1/\varepsilon))$ on every $B_p^n$ ($1 < p < \infty$). Figure~\ref{fig:before-after} (page~\pageref{fig:before-after}) and Table~\ref{tab:before-after} summarize the before-and-after picture; our proofs combine Baire category and $(n - 1)$-dimensional Hausdorff measure with~\cite{BT01,GPT13,Faw19,Tar51}.

\begin{table}[htb]
\centering
\caption{Before-and-after summary of our main results for unbounded-integer ($B = \infty$, arbitrary real data) conic MIP extended formulations ($F$: facet count; $f$: linear-inequality count; $k$: unbounded integer variables; $s_{\mathrm{cont}}$: continuous auxiliary variables; $d_H$: Hausdorff distance; $H_2$: binary entropy).}
\label{tab:before-after}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{6.2cm}@{}}
\toprule
Question & Prior State & This Paper \\
\midrule
Conic hierarchy at $B = \infty$ (real data) & Continuous ($k = 0$) chain $\mathrm{LP} \subsetneq \mathrm{SOCP} \subsetneq \mathrm{PSD} \subsetneq \mathrm{CONVEX}$~\cite{BT01,GPT13,Faw19,Tar51}; rational MILPs~\cite{Mey74,Jer87}; $D_2 \notin \mathrm{MIP\text{-}LP}_{B=\infty}$ is elementary; $\mathrm{SOCP}$ vs.\ $\mathrm{PSD}$ vs.\ $\mathrm{CONVEX}$ at $B = \infty$ unknown & Strict four-way separation $\mathrm{MIP\text{-}LP}_{B=\infty} \subsetneq \mathrm{MIP\text{-}SOCP}_{B=\infty} \subsetneq \mathrm{MIP\text{-}PSD}_{B=\infty} \subsetneq \mathrm{MIP\text{-}CONVEX}_{B=\infty}$ on compact witnesses $D_2$, $\mathcal{S}_3$, $K_{\exp}$ (Thm.~\ref{thm:four-way-mip}(a)) \\
\addlinespace[3pt]
Approximate $\mathrm{MIP\text{-}CONVEX}_{B=\infty}$ on $S^{n-1}$ & Exact $\Z^k / 2\Z^k$ parity-midpoint obstruction~\cite[Lem.~4.1]{LVZ22}; no known quantitative Hausdorff lower bound on $S^{n-1}$ & For $\delta \in (0, 1/16)$, $d_H(S, S^{n-1}) \le \delta$ forces $k \ge \max((1 - H_2(4\delta))n,\; \frac{n-1}{2}\log_2(1/\delta) - (3n - 2))$, leading term tight as $\delta \to 0$ ($n$ fixed, Thm.~\ref{thm:four-way-mip}(b)) \\
\addlinespace[3pt]
Direct $B = \infty$ $\mathrm{MIP\text{-}LP}$ facet count & Classical $k = 0$ bound $F \le \binom{f}{\lfloor f/2\rfloor}$ and $f > \log_2 N$~\cite{Bal79,Spe28,Zie95}; rational finiteness~\cite{Mey74,Jer87}; real-data $B = \infty$ effect of arbitrary $k, s_{\mathrm{cont}}$ unknown & Collapse back to the $k = 0$ ceiling: $K$ is a polytope with $F \le \binom{f}{\lfloor f/2\rfloor}$ independent of $k, s_{\mathrm{cont}}$; regular $N$-gon needs $f > \log_2 N$ (Lem.~\ref{lem:sperner-fibers}, Thm.~\ref{thm:miplp-collapse}(a)) \\
\addlinespace[3pt]
Approximating $B_2^n$ and $B_p^n$ ($1 < p < \infty$) & Continuous ($k = 0$) $O(n\log\frac{1}{\varepsilon})$ upper bound and $\Omega(n\log\frac{1}{\varepsilon})$ lower bound on $B_2^n$~\cite[Prop.~3.1]{BN01}; direct real-data $B = \infty$ lower bounds unknown & $f > \frac{n-1}{2}\log_2\frac{1}{2\varepsilon} + 1$ on $B_2^n$ ($\varepsilon \in (0,1)$, preserving~\cite[Prop.~3.1]{BN01}) and $f = \Omega_p(n\log\frac{1}{\varepsilon})$ on $B_p^n$ for small $\varepsilon$ depending on $p$ (Thm.~\ref{thm:miplp-collapse}(b,c)) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Organization.} Section~\ref{sec:model} defines the unbounded-integer conic MIP classes and direct $\mathrm{MIP\text{-}LP}$ representations. Section~\ref{sec:four-way-mip} proves Theorem~\ref{thm:four-way-mip}. Section~\ref{sec:miplp-collapse} proves Lemma~\ref{lem:sperner-fibers} and Theorem~\ref{thm:miplp-collapse}. Section~\ref{sec:discussion} discusses outer convex hulls $\operatorname{conv}(\mathrm{MIP\text{-}LP}_{B=\infty})$ and quantitative conic approximation.

\section{Model and Preliminaries}\label{sec:model}

For each of the three closed-cone families $\mathcal{C} \in \{\mathrm{LP}, \mathrm{SOCP}, \mathrm{PSD}\}$, a subset $S \subseteq \R^n$ belongs to the \emph{unbounded-integer mixed-integer conic class} $\mathrm{MIP\text{-}}\mathcal{C}_{B=\infty}$ if there exist finite integers $k, s_{\mathrm{cont}} \ge 0$, a finite-dimensional closed convex cone $\mathcal{K} \in \mathcal{C}$---specifically $\R_+^m$ for $\mathrm{LP}$, a finite product $\prod_{r=1}^R \mathcal{L}_{d_r}$ of Lorentz cones $\mathcal{L}_d := \{(t, \mathbf{u}) \in \R \times \R^{d-1} : t \ge \|\mathbf{u}\|_2\}$ for $\mathrm{SOCP}$, and the cone $\mathbb{S}_+^s$ of $s \times s$ real symmetric positive semidefinite matrices for $\mathrm{PSD}$---and an arbitrary real affine map $\mathcal{A}$ such that
\begin{equation}\label{eq:mip-c-def}
  S \;=\; \pi_x\Bigl(\bigl\{(\mathbf{x}, \mathbf{y}, \mathbf{z}) \in \R^n \times \Z^k \times \R^{s_{\mathrm{cont}}} : \mathcal{A}(\mathbf{x}, \mathbf{y}, \mathbf{z}) \in \mathcal{K}\bigr\}\Bigr) \;=\; \bigcup_{\mathbf{y} \in \Z^k} S_{\mathbf{y}}.
\end{equation}
For the fourth class $\mathrm{MIP\text{-}CONVEX}_{B=\infty}$, a subset $S \subseteq \R^n$ belongs to $\mathrm{MIP\text{-}CONVEX}_{B=\infty}$ if there exist $k \ge 0$ and an arbitrary (not necessarily closed) convex set $Q \subseteq \R^n \times \R^k$ such that $S = \pi_x(Q \cap (\R^n \times \Z^k))$ (projecting out any continuous auxiliary variables $\mathbf{z} \in \R^{s_{\mathrm{cont}}}$ preserves convexity). The continuous ($k = 0$) classes satisfy $\mathrm{LP} \subseteq \mathrm{SOCP} \subseteq \mathrm{PSD} \subseteq \mathrm{CONVEX}$, and each $\mathcal{C}$ embeds into $\mathrm{MIP\text{-}}\mathcal{C}_{B=\infty}$ at $k = 0$.

For approximation and geometry, let $d_H(S, X) := \max(\sup_{\mathbf{x} \in X}\operatorname{dist}(\mathbf{x}, S),\, \sup_{\mathbf{u} \in S}\operatorname{dist}(\mathbf{u}, X))$ denote Euclidean Hausdorff distance, let $H_2(\tau) := -\tau\log_2\tau - (1 - \tau)\log_2(1 - \tau)$ denote binary entropy, and let $B_p^n := \{\mathbf{x} \in \R^n : \|\mathbf{x}\|_p \le 1\}$ ($1 < p < \infty$) be the unit $\ell_p$-ball with boundary sphere $S^{n-1} := \partial B_2^n$. In Section~\ref{sec:miplp-collapse}, $\mathcal{H}^{n-1}$ denotes $(n - 1)$-dimensional Hausdorff measure, $\operatorname{relint}$ and $\partial_{\mathrm{rel}}$ denote relative interior and relative boundary, and $\mathrm{Sk}_{n-2}(P)$ denotes the union of all faces of a polyhedron $P$ of dimension at most $n - 2$.

In the linear tier, we track the exact inequality count $f$. A compact convex body $K \subset \R^n$ (compact, convex, with nonempty interior) is \emph{directly represented by an unbounded-integer $\mathrm{MIP\text{-}LP}$} with $f \ge 1$ linear inequalities, $k \ge 0$ unbounded integer variables $\mathbf{y} \in \Z^k$, and $s_{\mathrm{cont}} \ge 0$ continuous auxiliary variables $\mathbf{z} \in \R^{s_{\mathrm{cont}}}$ if
\begin{equation}\label{eq:direct-miplp-def}
  K \;=\; \pi_x\Bigl\{(\mathbf{x}, \mathbf{y}, \mathbf{z}) \in \R^n \times \Z^{k} \times \R^{s_{\mathrm{cont}}} : A\mathbf{x} + C\mathbf{y} + E\mathbf{z} \le \mathbf{b}\Bigr\} \;=\; \bigcup_{\mathbf{y} \in \Z^{k}} Q_{\mathbf{y}},
\end{equation}
where $A \in \R^{f \times n}$, $C \in \R^{f \times k}$, $E \in \R^{f \times s_{\mathrm{cont}}}$, $\mathbf{b} \in \R^f$, and $Q_{\mathbf{y}} := \pi_x\{(\mathbf{x}, \mathbf{z}) : A\mathbf{x} + E\mathbf{z} \le \mathbf{b} - C\mathbf{y}\}$ is the projected $\mathbf{y}$-fiber polyhedron. The word \emph{direct} means that the union $\bigcup_{\mathbf{y}} Q_{\mathbf{y}}$ equals $K$ itself, without taking an outer convex hull $\operatorname{conv}(\bigcup_{\mathbf{y}} Q_{\mathbf{y}})$. Definition~\eqref{eq:direct-miplp-def} counts inequality rows (any linear equality may be written as two opposite inequalities or eliminated in $\mathbf{z}$).

\section{Four-Way Conic Separation and Sphere Packing}\label{sec:four-way-mip}

We first prove that unbounded integer variables never collapse any adjacent pair in the four-tier conic hierarchy on compact convex bodies, and we establish a quantitative integer-variable lower bound for Hausdorff approximation of the unit sphere $S^{n-1}$ (illustrated in Figure~\ref{fig:conic-nesting}).

\begin{theorem}[Four-way $B = \infty$ conic hierarchy separation and approximate $\mathrm{MIP\text{-}CONVEX}$ barriers]\label{thm:four-way-mip}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Four-way strict separation on explicit compact convex bodies:} Across all finite $k \ge 0$ (unbounded $\mathbf{y} \in \Z^k$, arbitrary real data) and all finite cone dimensions,
  \[
    \mathrm{MIP\text{-}LP}_{B=\infty} \;\subsetneq\; \mathrm{MIP\text{-}SOCP}_{B=\infty} \;\subsetneq\; \mathrm{MIP\text{-}PSD}_{B=\infty} \;\subsetneq\; \mathrm{MIP\text{-}CONVEX}_{B=\infty},
  \]
  witnessed by explicit compact convex sets lying in the $k = 0$ continuous class on the right yet outside the entire $B = \infty$ class on the left:
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
    \item the unit disk $D_2 := \{(x, y) \in \R^2 : x^2 + y^2 \le 1\} \in \mathrm{SOCP} \setminus \mathrm{MIP\text{-}LP}_{B=\infty}$;
    \item the compact $3 \times 3$ density-matrix spectrahedron $\mathcal{S}_3 := \{X \in \mathbb{S}_+^3 : \operatorname{Tr}(X) = 1\} \in \mathrm{PSD} \setminus \mathrm{MIP\text{-}SOCP}_{B=\infty}$;
    \item the truncated exponential epigraph $K_{\exp} := \{(x, y) \in [0, 1] \times [0, e] : y \ge e^x\} \in \mathrm{CONVEX} \setminus \mathrm{MIP\text{-}PSD}_{B=\infty}$.
  \end{itemize}
  \item \emph{Quantitative approximate $\mathrm{MIP\text{-}CONVEX}$ barrier on $S^{n-1}$:} For every $n \ge 2$ and every $\delta \in (0, 1/16)$, every unbounded-integer $\mathrm{MIP\text{-}CONVEX}_{B=\infty}$ set $S = \pi_x(Q \cap (\R^n \times \Z^k))$ (for \emph{arbitrary} convex $Q \subseteq \R^n \times \R^k$) obeying $d_H(S, S^{n-1}) \le \delta$ requires
  \[
    k \;\ge\; \max\!\left(\bigl(1 - H_2(4\delta)\bigr)\,n,\;\; \frac{n - 1}{2}\log_2(1 / \delta) - (3n - 2)\right)
  \]
  unbounded integer variables.
\end{enumerate}
\end{theorem}

\begin{figure}[htb]
\centering
\resizebox{0.88\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[xshift=0cm]
    \node[font=\small\bfseries] at (4.60, 5.95) {(a) Strict Four-Way $B = \infty$ Conic Nesting (Thm.~\ref*{thm:four-way-mip}(a))};

    \draw[fill=accentamberfill!75, draw=accentamber, thick, rounded corners=8pt] (0.00, 0.15) rectangle (9.35, 5.42);
    \node[font=\footnotesize\bfseries, text=accentamber!85!black, anchor=north west] at (0.20, 5.25) {$\mathrm{MIP\text{-}CONVEX}_{B=\infty}$};
    \node[font=\scriptsize, text=failred!85!black, anchor=north east] at (9.15, 5.25) {Witness: $K_{\exp} = \{y \ge e^x \text{ on } [0,1]{\times}[0,e]\}$};

    \draw[fill=accentpurplefill!80, draw=accentpurple, thick, rounded corners=7pt] (0.40, 0.45) rectangle (8.80, 4.32);
    \node[font=\footnotesize\bfseries, text=accentpurple!90!black, anchor=north west] at (0.65, 4.15) {$\mathrm{MIP\text{-}PSD}_{B=\infty}$};
    \node[font=\scriptsize, text=failred!85!black, anchor=north east] at (8.55, 4.15) {Witness: $\mathcal{S}_3 = \{X \in \mathbb{S}_+^3 : \operatorname{Tr}(X) = 1\}$};

    \draw[fill=accentbluefill!85, draw=accentblue, thick, rounded corners=6pt] (0.85, 0.78) rectangle (8.35, 3.22);
    \node[font=\footnotesize\bfseries, text=accentblue!90!black, anchor=north west] at (1.10, 3.05) {$\mathrm{MIP\text{-}SOCP}_{B=\infty}$};
    \node[font=\scriptsize, text=failred!85!black, anchor=north east] at (8.10, 3.05) {Witness: unit disk $D_2$};

    \draw[fill=okgreenfill!90, draw=okgreen, thick, rounded corners=5pt] (1.35, 1.08) rectangle (7.85, 2.20);
    \node[font=\footnotesize\bfseries, text=okgreen!85!black, align=center] at (4.60, 1.64) {$\mathrm{MIP\text{-}LP}_{B=\infty}$\\[2pt]\normalfont\scriptsize (Direct compact convex bodies: $F \le \binom{f}{\lfloor f/2\rfloor}$)};
  \end{scope}

  \begin{scope}[xshift=10.1cm]
    \node[font=\small\bfseries] at (4.95, 5.95) {(b) Parity-Midpoint Obstruction on $S^{n-1}$ (Thm.~\ref*{thm:four-way-mip}(b))};

    \fill[accentbluefill!45] (2.40, 2.80) circle (2.15);
    \fill[white] (2.40, 2.80) circle (1.68);
    \draw[accentblue, thick, dashed] (2.40, 2.80) circle (2.15);
    \draw[accentblue, thick, dashed] (2.40, 2.80) circle (1.68);
    \draw[okgreen, very thick] (2.40, 2.80) circle (1.92);

    \coordinate (xi) at ({2.40 + 1.92*cos(145)}, {2.80 + 1.92*sin(145)});
    \coordinate (xj) at ({2.40 + 1.92*cos(42)}, {2.80 + 1.92*sin(42)});
    \coordinate (mid) at ($0.5*(xi)+0.5*(xj)$);

    \draw[failred, very thick, densely dashed] (xi) -- (xj);
    \fill[okgreen!85!black] (xi) circle (3pt);
    \node[okgreen!85!black, font=\scriptsize\bfseries, anchor=south east] at ($(xi)+(-0.08,0.08)$) {$\mathbf{x}_i$ ($\mathbf{y}_i$)};
    \fill[okgreen!85!black] (xj) circle (3pt);
    \node[okgreen!85!black, font=\scriptsize\bfseries, anchor=south west] at ($(xj)+(0.00,0.26)$) {$\mathbf{x}_j$ ($\mathbf{y}_j \equiv \mathbf{y}_i \bmod 2$)};
    \fill[failred] (mid) circle (3.2pt);
    \node[failred!85!black, font=\scriptsize\bfseries, below] at ($(mid)+(0,-0.06)$) {$\overline{\mathbf{x}} \in S$};

    \node[okgreen!85!black, font=\scriptsize\bfseries] at (2.40, 0.34) {$S^{n-1}$ with $\delta$-neighborhood};

    \node[draw=failred, fill=failredfill!55, thick, rounded corners=3.5pt, inner sep=5.5pt, align=left, text width=4.05cm, font=\scriptsize] at (7.45, 2.08) {
      \textbf{If $M \ge 2^k + 1$:} \\[3pt]
      Pigeonhole on $\Z^k / 2\Z^k$ gives $\mathbf{y}_i \equiv \mathbf{y}_j \pmod 2$.\\[4pt]
      Convexity puts midpoint $\overline{\mathbf{x}} = \frac{\tilde{\mathbf{x}}_i + \tilde{\mathbf{x}}_j}{2} \in S$ (for nearby lifts $\tilde{\mathbf{x}}_i, \tilde{\mathbf{x}}_j \in S$) at distance $> \delta$ from $S^{n-1}$, contradicting $d_H(S, S^{n-1}) \le \delta$.\\[5pt]
      Hence $k \ge \lceil \log_2 M \rceil$.
    };
  \end{scope}
\end{tikzpicture}%
}
\caption{Geometric structure of Theorem~\ref{thm:four-way-mip}. (a)~With any finite number of unbounded integer variables $\mathbf{y} \in \Z^k$, the four conic MIP classes remain strictly separated on the compact convex witnesses $D_2$, $\mathcal{S}_3$, and $K_{\exp}$. (b)~Schematic of the approximate parity-midpoint obstruction on $S^{n-1}$ (illustrated in $n = 2$): any set of $M > 2^k$ well-separated points forces two lifts with matching integer parity mod~$2$, whose convex midpoint lies in $S$ yet falls strictly outside the $\delta$-tubular neighborhood of $S^{n-1}$.}
\label{fig:conic-nesting}
\end{figure}

\begin{proof}
(a) The inclusions follow from $\R_+ = \mathcal{L}_1$ and the standard arrow-matrix embedding $\mathcal{L}_d \hookrightarrow \mathbb{S}_+^d$. We prove strictness of all three inclusions:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{$D_2 \notin \mathrm{MIP\text{-}LP}_{B=\infty}$:} (Elementary.) Suppose $D_2 = \bigcup_{\mathbf{y} \in \Z^k} S_{\mathbf{y}}$ with each $S_{\mathbf{y}}$ a polyhedron. By strict convexity of $D_2$, every boundary point $\mathbf{u} \in S_{\mathbf{y}} \cap S^1$ must be an extreme point of $S_{\mathbf{y}}$. Every polyhedron has only finitely many extreme points, making $S_{\mathbf{y}} \cap S^1$ finite for each $\mathbf{y} \in \Z^k$ and hence $S^1 = \bigcup_{\mathbf{y} \in \Z^k}(S_{\mathbf{y}} \cap S^1)$ countable, a contradiction.

  \item \emph{$\mathcal{S}_3 \notin \mathrm{MIP\text{-}SOCP}_{B=\infty}$:} The idea is to use Baire category to pin an open arc of the rank-$1$ moment curve inside a single bounded $\mathrm{SOCP}$ fiber, reducing the unbounded-integer question back to Fawzi's continuous $\mathrm{SOCP}$ lower bound~\cite{Faw19}. Identify the trace-$1$ affine subspace $\{X \in \mathbb{S}^3 : \operatorname{Tr}(X) = 1\}$ with $\R^5$, and suppose $\mathcal{S}_3 = \bigcup_{\mathbf{y} \in \Z^k} \pi_x(\widehat{Q}_{\mathbf{y}})$ with lifted fibers $\widehat{Q}_{\mathbf{y}} := \{(\mathbf{x}, \mathbf{z}) \in \R^5 \times \R^{s_{\mathrm{cont}}} : \mathcal{A}(\mathbf{x}, \mathbf{y}, \mathbf{z}) \in \prod_{r=1}^R \mathcal{L}_{d_r}\}$. For each $\mathbf{y} \in \Z^k$ and $M \in \Z_{\ge 1}$, define the compact truncated projection
  \[
    S_{\mathbf{y}, M} \;:=\; \pi_x\bigl(\widehat{Q}_{\mathbf{y}} \cap [-M, M]^{5 + s_{\mathrm{cont}}}\bigr) \;\subseteq\; \mathcal{S}_3.
  \]
  By Ben-Tal and Nemirovski's tower-of-variables decomposition~\cite{BT01}, each $\mathcal{L}_{d_r}$ lifts into $O(d_r)$ copies of $\mathcal{L}_3$ whose intermediate scalar variables are bounded by the apex coordinate of $\mathcal{L}_{d_r}$ (hence bounded on $[-M, M]^{5 + s_{\mathrm{cont}}}$), and the box slacks $M \pm x_j, M \pm z_\ell \ge 0$ use $2(5 + s_{\mathrm{cont}})$ copies of $\R_+ \subset \mathcal{L}_3$ while making $\mathbf{x}$ an affine function $X(u)$ of the lifted cone point $u \in \mathcal{L}_3^{s''}$. Thus every $S_{\mathbf{y}, M}$ is the affine image of a compact affine slice $L_{\mathbf{y}, M} \cap \mathcal{L}_3^{s''}$ for a \emph{fixed} finite integer $s'' = O(\sum_{r=1}^R d_r + s_{\mathrm{cont}})$ independent of $\mathbf{y}$ and $M$.

  Consider the compact rank-$1$ moment curve $\Gamma := \{X_0(t) : t \in [0, 1]\} \subset \partial \mathcal{S}_3$, where $v(t) := (1, t, t^2)^\top$ and $X_0(t) := v(t)v(t)^\top / (1 + t^2 + t^4)$. Because $\Gamma = \bigcup_{\mathbf{y} \in \Z^k, M \ge 1}(\Gamma \cap S_{\mathbf{y}, M})$ is a countable union of closed subsets of $\Gamma$, the Baire Category Theorem yields a fixed pair $(\mathbf{y}^*, M^*)$ and an open interval $(a, b) \subseteq [0, 1]$ ($a < b$) such that $\{X_0(t) : t \in (a, b)\} \subseteq S^* := S_{\mathbf{y}^*, M^*} \subseteq \mathcal{S}_3$; set $L^* := L_{\mathbf{y}^*, M^*}$.

  Fix any integer $n \ge 1$, put $h := \frac{b - a}{n + 1}$ and $t_i := a + ih \in (a, b)$ ($i \in [n]$), and define
  \[
    T \;:=\; \begin{pmatrix} 1 & 0 & 0 \\ a & h & 0 \\ a^2 & 2ah & h^2 \end{pmatrix} \in \mathrm{GL}(3, \R),
    \qquad T v(i) = v(t_i) \quad (\forall\, i \in [n]).
  \]
  Let $\{W_\beta\}_{\beta} \subset \mathbb{S}_+^3$ be the finite family of dual PSD witness matrices constructed in~\cite[Section~3]{Faw19} so that $A_n := [\langle W_\beta, v(i)v(i)^\top \rangle]_{i \in [n], \beta}$ is Fawzi's $n$-row moment-curve slack submatrix of $\mathbb{S}_+^3$, and define $\operatorname{rank}_{\mathrm{SOC}}(A_n)$ as the minimum $m$ such that $A_n(i, \beta) = \langle p_i, q_\beta \rangle$ for vectors $p_i, q_\beta \in \mathcal{L}_3^m$. Put $\widetilde{W}_\beta := (T^\top)^{-1} W_\beta T^{-1} \in \mathbb{S}_+^3$. Every affine functional $g_\beta(u) := \langle \widetilde{W}_\beta, X(u) \rangle$ is nonnegative on the compact slice $L^* \cap \mathcal{L}_3^{s''}$ (since $X(u) \in S^* \subseteq \mathcal{S}_3$), while for lifts $u_i \in L^* \cap \mathcal{L}_3^{s''}$ of $X_0(t_i) \in S^*$ we have
  \[
    g_\beta(u_i) \;=\; \langle \widetilde{W}_\beta, X_0(t_i) \rangle \;=\; \frac{\langle W_\beta, v(i)v(i)^\top \rangle}{1 + t_i^2 + t_i^4}.
  \]
  Let $F \unlhd \mathcal{L}_3^{s''}$ be the minimal face of $\mathcal{L}_3^{s''}$ containing $L^* \cap \mathcal{L}_3^{s''}$. Every face of $\mathcal{L}_3$ is linearly isometric to $\{0\}$, $\R_+$, or $\mathcal{L}_3$, so $F$ is self-dual in its linear span ($F^* = F$ inside $\operatorname{span}(F)$), sits inside $\mathcal{L}_3^{s''}$, and meets $L^*$ in its relative interior (Slater strict feasibility). By strong conic duality~\cite{BT01,GPT13}, the minimization $\inf_{u \in L^* \cap F} g_\beta(u) =: c_\beta \ge 0$ attains dual optimality, yielding $w_\beta \in F$ such that $g_\beta(u) = \langle u, w_\beta \rangle + c_\beta$ for all $u \in L^* \cap F$. Evaluating at $u_i \in L^* \cap F$, absorbing $c_\beta \ge 0$ via one additional $\R_+ \subset \mathcal{L}_3$ factor, and rescaling row~$i$ by $1 + t_i^2 + t_i^4 > 0$ gives $\operatorname{rank}_{\mathrm{SOC}}(A_n) \le s'' + 1$ for every $n \ge 1$. This contradicts Fawzi's theorem~\cite[Theorem~3]{Faw19} (see also~\cite[Theorems~1--2]{Faw19}) that $\operatorname{rank}_{\mathrm{SOC}}(A_n) \to \infty$ as $n \to \infty$.

  \item \emph{$K_{\exp} \notin \mathrm{MIP\text{-}PSD}_{B=\infty}$:} Suppose $K_{\exp} = \bigcup_{\mathbf{y} \in \Z^k} \pi_x(\widehat{Q}_{\mathbf{y}})$ where each lifted fiber $\widehat{Q}_{\mathbf{y}} \subseteq \R^2 \times \R^{s_{\mathrm{cont}}}$ is a spectrahedron. Each truncated projection $S_{\mathbf{y}, M} := \pi_x(\widehat{Q}_{\mathbf{y}} \cap [-M, M]^{2 + s_{\mathrm{cont}}})$ is compact, and by Tarski--Seidenberg quantifier elimination~\cite{Tar51} it is a semialgebraic subset of $\R^2$. Applying the Baire Category Theorem to $\{(x, e^x) : x \in [0, 1]\} \subset \partial K_{\exp}$ yields a compact semialgebraic set $S^* \subseteq K_{\exp}$ containing an open arc $\{(x, e^x) : x \in (a, b)\}$, which necessarily lies in $\partial S^*$. Because closure and interior preserve semialgebraicity and $S^*$ is closed, $\partial S^*$ is a nonempty semialgebraic subset of $\R^2$ with empty interior. Writing $\partial S^*$ as a finite union of nonempty basic semialgebraic cells yields a nontrivial polynomial equation $g_r(x, y) = 0$ on each cell, so the nonzero polynomial $P(x, y) := \prod_r g_r(x, y) \in \R[x, y] \setminus \{0\}$ obeys $P(x, e^x) \equiv 0$ on $(a, b)$. This contradicts the transcendence of $e^x$ over $\R[x]$: choosing a minimal-degree relation $\sum_{j=0}^d p_j(x) e^{jx} \equiv 0$ with $p_0, p_d \not\equiv 0$ ($d \ge 1$, since $p_0 \not\equiv 0$ cannot vanish on $(a, b)$), differentiating $\deg(p_0) + 1$ times, and dividing by $e^x > 0$ eliminates $p_0$ while preserving $\deg(p_d)$ on $e^{(d-1)x}$, contradicting minimality of~$d$.
\end{enumerate}

(b) \emph{Approximate parity-midpoint lemma (quantitatively extending~\cite[Lemma~4.1]{LVZ22}):} Suppose $X \subseteq \R^n$ contains $M \ge 2$ points $\mathbf{x}_1, \dots, \mathbf{x}_M$ with $\operatorname{dist}(\frac{\mathbf{x}_i + \mathbf{x}_j}{2}, X) > 2\delta$ for all $i < j$ ($M \le 1$ is trivial), and $S = \pi_x(Q \cap (\R^n \times \Z^k))$ satisfies $d_H(S, X) \le \delta$. Set $\varepsilon_0 := \frac{1}{2}\min_{i < j}(\operatorname{dist}(\frac{\mathbf{x}_i + \mathbf{x}_j}{2}, X) - 2\delta) > 0$. Since $d_H(S, X) \le \delta$ (without requiring $S$ or $Q$ to be closed), for each $i \in [M]$ there exists $(\tilde{\mathbf{x}}_i, \mathbf{y}_i) \in Q \cap (\R^n \times \Z^k)$ with $\|\tilde{\mathbf{x}}_i - \mathbf{x}_i\|_2 < \delta + \varepsilon_0$. If $M \ge 2^k + 1$, the pigeonhole principle on $\Z^k / 2\Z^k$ yields $i < j$ with $\mathbf{y}_i \equiv \mathbf{y}_j \pmod 2$. Then $\overline{\mathbf{y}} := \frac{1}{2}(\mathbf{y}_i + \mathbf{y}_j) \in \Z^k$ and by convexity of $Q$, $\overline{\mathbf{x}} := \frac{1}{2}(\tilde{\mathbf{x}}_i + \tilde{\mathbf{x}}_j) \in S$. Yet $\|\overline{\mathbf{x}} - \frac{\mathbf{x}_i + \mathbf{x}_j}{2}\|_2 < \delta + \varepsilon_0$, giving $\operatorname{dist}(\overline{\mathbf{x}}, X) > (2\delta + 2\varepsilon_0) - (\delta + \varepsilon_0) = \delta + \varepsilon_0 > \delta$, contradicting $d_H(S, X) \le \delta$. Hence $k \ge \lceil \log_2 M \rceil$.

Applying this to $X = S^{n-1}$ ($\delta \in (0, 1/16)$) in two ways yields both terms:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \emph{Binary Gilbert--Varshamov:} Take a maximal subset $\{\mathbf{x}_1, \dots, \mathbf{x}_M\} \subset \{\pm 1/\sqrt{n}\}^n$ of pairwise Hamming distance $\ge 4\delta n$. For $i < j$, $\langle \mathbf{x}_i, \mathbf{x}_j \rangle \le 1 - 8\delta$, so $\|\frac{\mathbf{x}_i + \mathbf{x}_j}{2}\|_2 \le \sqrt{1 - 4\delta} < 1 - 2\delta$ strictly ($\operatorname{dist} > 2\delta$) and $M \ge 2^n / \sum_{j=0}^{\lfloor 4\delta n \rfloor} \binom{n}{j} \ge 2^{(1 - H_2(4\delta))n}$, yielding $k \ge (1 - H_2(4\delta))n$.
  \item \emph{Annular volume packing:} Put $\eta := 4\sqrt{\delta} \in (0, 1)$ and take a maximal $\eta$-separated subset $\{\mathbf{x}_1, \dots, \mathbf{x}_M\} \subset S^{n-1}$. For $i < j$, $\|\frac{\mathbf{x}_i + \mathbf{x}_j}{2}\|_2 = \sqrt{1 - \|\frac{\mathbf{x}_i - \mathbf{x}_j}{2}\|_2^2} \le \sqrt{1 - 4\delta} < 1 - 2\delta$. Every point in the spherical shell $B_2^n \setminus (1 - \eta)B_2^n$ lies within Euclidean distance $2\eta$ of some $\mathbf{x}_i$, so volume comparison (using $(1 - \eta)^n \le 1 - \eta$) gives $\eta \le 1 - (1 - \eta)^n \le M (2\eta)^n$, whence $M \ge 2^{-(3n - 2)}\delta^{-(n - 1)/2}$ and $k \ge \frac{n - 1}{2}\log_2(1/\delta) - (3n - 2)$.
\end{itemize}
\emph{Tightness:} As $\delta \to 0$ for fixed $n$, a $\delta$-approximating polytope of $B_2^n$ has $F = \Theta(\delta^{-(n-1)/2})$ facets, so its boundary is a union of $F$ convex facets admitting a binary-indexed representation with $k = \lceil\log_2 F\rceil = \frac{n - 1}{2}\log_2(1/\delta) + O(n)$ binary variables; thus the leading term in Part~(b) is asymptotically tight.
\end{proof}

\section{Sperner Antichains and Direct \texorpdfstring{$\mathrm{MIP\text{-}LP}$}{MIP-LP} Collapse to Polytopes}\label{sec:miplp-collapse}

We now show that in a \emph{direct} unbounded-integer $\mathrm{MIP\text{-}LP}$ representation~\eqref{eq:direct-miplp-def} of a compact convex body $K \subset \R^n$, allowing arbitrarily many unbounded integer variables $k$ and continuous variables $s_{\mathrm{cont}}$ cannot increase the facet count of $K$ beyond the continuous ($k = 0$) Sperner ceiling in the inequality count $f$ alone (Figure~\ref{fig:sperner-collapse}). Intuitively, eliminating the continuous variables $\mathbf{z}$ depends only on the coefficient matrix $E$, so every integer fiber $Q_{\mathbf{y}}$ draws its facet normals from one finite set of unit normals obtained from a Sperner antichain of ray supports.

\begin{lemma}[Projection-cone Sperner antichain bound on all fibers]\label{lem:sperner-fibers}
For every $f \ge 1$ and every $A \in \R^{f \times n}, C \in \R^{f \times k}, E \in \R^{f \times s_{\mathrm{cont}}}, \mathbf{b} \in \R^f$, there exists a fixed finite set of unit normals $\mathcal{N} \subset S^{n-1}$ (independent of $k, C, \mathbf{b}, \mathbf{y}$) of size $|\mathcal{N}| \le \binom{f}{\lfloor f/2 \rfloor} < 2^f$ (independent also of $s_{\mathrm{cont}}$) such that every nonempty fiber $Q_{\mathbf{y}}$ in~\eqref{eq:direct-miplp-def} is a finite intersection of halfspaces $\{\mathbf{x} \in \R^n : \nu^\top \mathbf{x} \le \beta_{\nu, \mathbf{y}}\}$ with $\nu \in \mathcal{N}$.
\end{lemma}

\begin{proof}
Consider the pointed polyhedral projection cone $\mathcal{P}_E := \{\lambda \in \R_{\ge 0}^f : E^\top \lambda = 0\}$. By Farkas' Lemma and Minkowski--Weyl projection duality~\cite{Bal79,Zie95}, $\mathbf{x} \in Q_{\mathbf{y}}$ if and only if $(A^\top \lambda)^\top \mathbf{x} \le (\mathbf{b} - C\mathbf{y})^\top \lambda$ for every extreme ray $\R_{\ge 0}\lambda \in \operatorname{Ext}(\mathcal{P}_E)$ (rays with $A^\top \lambda = 0$ decide only whether $Q_{\mathbf{y}}$ is nonempty). Let $I(\lambda) := \{j \in [f] : \lambda_j > 0\}$ denote the support of $\lambda$. If two distinct extreme rays $\R_{\ge 0}\lambda^{(1)}, \R_{\ge 0}\lambda^{(2)}$ satisfied $I(\lambda^{(1)}) \subseteq I(\lambda^{(2)})$ (including equality), taking $t^* := \min_{j \in I(\lambda^{(1)})} (\lambda^{(2)}_j / \lambda^{(1)}_j) > 0$ would decompose $\lambda^{(2)} = t^*\lambda^{(1)} + (\lambda^{(2)} - t^*\lambda^{(1)})$ into two non-collinear nonzero vectors in $\mathcal{P}_E$, contradicting extremality of $\R_{\ge 0}\lambda^{(2)}$. Hence $\R_{\ge 0}\lambda \mapsto I(\lambda)$ is injective and its image is an antichain in $2^{[f]}$. By Sperner's theorem~\cite{Spe28}, $|\operatorname{Ext}(\mathcal{P}_E)| \le \binom{f}{\lfloor f/2 \rfloor} < 2^f$. Normalizing each nonzero $A^\top \lambda$ produces $\mathcal{N}$.
\end{proof}

\begin{figure}[htb]
\centering
\resizebox{0.85\textwidth}{!}{%
\begin{tikzpicture}[font=\footnotesize]
  \begin{scope}[xshift=0cm]
    \node[font=\small\bfseries] at (4.65, 5.75) {(a) Shared Sperner Antichain of Normals (Lem.~\ref*{lem:sperner-fibers})};

    \draw[fill=accentbluefill!65, draw=accentblue, thick, fill opacity=0.75]
      (1.65, 0.80) -- (3.45, 0.80) -- (4.11, 1.90) -- (3.45, 3.00) -- (0.69, 3.00) -- (0.51, 2.70) -- cycle;

    \draw[fill=accentamberfill!75, draw=accentamber, thick, fill opacity=0.72]
      (2.85, 0.80) -- (4.05, 0.80) -- (5.19, 2.70) -- (4.35, 4.10) -- (2.85, 4.10) -- (1.86, 2.45) -- cycle;

    \draw[fill=accentpurplefill!70, draw=accentpurple, thick, fill opacity=0.72]
      (1.65, 4.60) -- (4.05, 4.60) -- (4.95, 3.10) -- (4.59, 2.50) -- (1.11, 2.50) -- (0.75, 3.10) -- cycle;

    \draw[draw=okgreen, very thick]
      (1.65, 0.80) -- (4.05, 0.80) -- (5.19, 2.70) -- (4.05, 4.60) -- (1.65, 4.60) -- (0.51, 2.70) -- cycle;

    \node[accentblue!90!black, font=\scriptsize\bfseries] at (1.82, 1.68) {$Q_{\mathbf{y}_1}$};
    \node[accentamber!90!black, font=\scriptsize\bfseries] at (4.30, 1.92) {$Q_{\mathbf{y}_2}$};
    \node[accentpurple!90!black, font=\scriptsize\bfseries] at (2.85, 3.72) {$Q_{\mathbf{y}_3}$};
    \node[okgreen!85!black, font=\scriptsize\bfseries] at (2.85, 0.36) {Body $K = \bigcup_{\mathbf{y}} Q_{\mathbf{y}}$};

    \draw[-{Stealth[length=2mm]}, very thick, failred] (2.85, 4.60) -- (2.85, 5.18);
    \node[failred!85!black, font=\scriptsize\bfseries, right] at (2.94, 5.02) {$\nu \in \mathcal{N}$};
    \draw[-{Stealth[length=2mm]}, very thick, failred] (1.08, 3.65) -- (0.58, 3.95);
    \draw[-{Stealth[length=2mm]}, very thick, failred] (4.62, 1.75) -- (5.12, 1.45);

    \node[draw=okgreen, fill=okgreenfill!45, thick, rounded corners=3pt, inner sep=5.5pt, align=left, text width=3.35cm, font=\scriptsize] at (7.60, 2.72) {
      \textbf{Fixed cone $\mathcal{P}_E$:}\\[3pt]
      Extreme ray supports form an antichain in $2^{[f]}$.\\[4pt]
      Hence $|\mathcal{N}| \le \binom{f}{\lfloor f/2\rfloor}$ for \emph{all} $\mathbf{y} \in \Z^{k}$.\\[4pt]
      Every fiber's facets have outer normals in $\mathcal{N}$, forcing $K = P_{\mathcal{N}}$.
    };
  \end{scope}

  \begin{scope}[xshift=10.05cm]
    \node[font=\small\bfseries] at (4.70, 5.75) {(b) Ball Approximation Lower Bounds (Thm.~\ref*{thm:miplp-collapse}(b,c))};

    \fill[accentbluefill!45] (2.25, 2.85) circle (1.65);
    \draw[accentblue, thick, dashed] (2.25, 2.85) circle (1.65);
    \fill[white] (2.25, 2.85) circle (1.26);
    \draw[okgreen, very thick] (2.25, 2.85) circle (1.26);

    \draw[failred!85!black, very thick]
      (2.25+1.44*1.0, 2.85+1.44*0.0)
      \foreach \a in {36,72,...,360}{ -- ({2.25+1.44*cos(\a)}, {2.85+1.44*sin(\a)}) };

    \node[okgreen!85!black, font=\footnotesize\bfseries] at (2.25, 2.85) {$B_2^n \subseteq K$};
    \node[accentblue!90!black, font=\footnotesize, anchor=south] at (2.25, 4.56) {$(1 + \varepsilon)B_2^n$};
    \node[failred!85!black, font=\footnotesize\bfseries, align=center, anchor=north] at (2.25, 1.05) {Polytope $K$:\\$\le \binom{f}{\lfloor f/2\rfloor}$ facets};

    \node[draw=okgreen, fill=okgreenfill!55, thick, rounded corners=3.5pt, inner sep=5.5pt, align=left, text width=4.70cm, font=\scriptsize] at (7.10, 2.80) {
      \textbf{Forced linear inequalities $f$:}\\[4pt]
      $\bullet$ \textbf{Regular $N$-gon $P_N$:}\\
      $f > \log_2 N$\\[5pt]
      $\bullet$ \textbf{Euclidean ball $B_2^n$ ($\varepsilon \in (0,1)$):}\\
      $f > \frac{n-1}{2}\log_2\!\bigl(\frac{1}{2\varepsilon}\bigr) + 1$ (matches~\cite{BN01} up to a constant factor)\\[5pt]
      $\bullet$ \textbf{All $\ell_p$-balls $B_p^n$ ($1 < p < \infty$):}\\
      $f = \Omega_p\!\left(n\log\frac{1}{\varepsilon}\right)$ via Clarkson~\cite{Cla36}.
    };
  \end{scope}
\end{tikzpicture}%
}
\caption{Sperner collapse to polytopes and $\ell_p$-ball lower bounds (Lemma~\ref{lem:sperner-fibers} and Theorem~\ref{thm:miplp-collapse}). (a)~Every integer fiber $Q_{\mathbf{y}}$ ($\mathbf{y} \in \Z^k$) draws its facet normals from one finite set of unit normals $\mathcal{N}$ obtained from a Sperner antichain of ray supports of size at most $\binom{f}{\lfloor f/2\rfloor}$, so every fiber facet has its outer normal in $\mathcal{N}$; $(n - 1)$-dimensional Hausdorff measure eliminates boundary points outside the exposed faces $F_\nu(K) := \{\mathbf{x} \in K : \nu^\top \mathbf{x} = h_K(\nu)\}$ (where $h_K(\nu) := \max_{\mathbf{u} \in K} \nu^\top \mathbf{u}$), forcing $K$ to equal the polytope $P_{\mathcal{N}} := \bigcap_{\nu \in \mathcal{N}}\{\mathbf{u} : \nu^\top \mathbf{u} \le h_K(\nu)\}$. (b)~Spherical-cap and Clarkson packing bounds on the resulting polytope $K$ yield $\Omega_p(n\log(1/\varepsilon))$ lower bounds on $B_2^n$ and every $B_p^n$ ($1 < p < \infty$).}
\label{fig:sperner-collapse}
\end{figure}

\begin{theorem}[All-dimension direct $\mathrm{MIP\text{-}LP}$ collapse to polytopes and $\ell_p$-ball barriers]\label{thm:miplp-collapse}
Let $n \ge 2$ and let $K \subset \R^n$ be any compact convex body directly represented by an unbounded-integer ($B = \infty$, arbitrary real data) $\mathrm{MIP\text{-}LP}$~\eqref{eq:direct-miplp-def} with $f \ge 1$ linear inequalities and arbitrary $k, s_{\mathrm{cont}} \ge 0$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Collapse to a polytope:} $K$ is necessarily a convex polytope with at most $\binom{f}{\lfloor f/2 \rfloor}$ facets. In particular, directly representing the regular $N$-gon $P_N \subset \R^2$ requires $f > \log_2 N$.
  \item \emph{Euclidean ball $B_2^n$ (preserving Ben-Tal and Nemirovski's $k = 0$ lower bound~\cite[Proposition~3.1]{BN01} and matching their upper bound~\cite{BN01} up to a constant factor for small $\varepsilon$):} For every $\varepsilon \in (0, 1)$, if $B_2^n \subseteq K \subseteq (1 + \varepsilon) B_2^n$, then
  \[
    f \;>\; \frac{n - 1}{2}\log_2\!\left(\frac{(1 + \varepsilon)^2}{2\varepsilon + \varepsilon^2}\right) + 1 \;\ge\; \frac{n - 1}{2}\log_2\!\left(\frac{1}{2\varepsilon}\right) + 1.
  \]
  \item \emph{All $\ell_p$-balls $B_p^n$ ($1 < p < \infty$):} Put $q := \frac{p}{p - 1}$ and $r := \max(p, q) \in [2, \infty)$. For every $\varepsilon \in (0, \frac{2}{r\cdot 4^r}]$, if $B_p^n \subseteq K \subseteq (1 + \varepsilon) B_p^n$, then
  \[
    f \;>\; \frac{n - 1}{r}\log_2\!\left(\frac{2(1 + \varepsilon)}{r\varepsilon}\right) - (2n - 1).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Translate $K$ so $\mathbf{0} \in \operatorname{int}(K)$ (which shifts only $\mathbf{b}$ in~\eqref{eq:direct-miplp-def}), let $\mathcal{N} \subset S^{n-1}$ ($|\mathcal{N}| \le \binom{f}{\lfloor f/2 \rfloor}$) be the finite normal set from Lemma~\ref{lem:sperner-fibers}, and set $h_K(\nu) := \max_{\mathbf{x} \in K} \nu^\top \mathbf{x} > 0$ and $F_\nu(K) := \{\mathbf{x} \in K : \nu^\top \mathbf{x} = h_K(\nu)\}$ for each $\nu \in \mathcal{N}$. Examine each nonempty fiber $Q_{\mathbf{y}} \subseteq K$ ($\mathbf{y} \in \Z^k$) by affine dimension:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item If $\dim(Q_{\mathbf{y}}) \le n - 2$, then its $(n - 1)$-dimensional Hausdorff measure vanishes: $\mathcal{H}^{n-1}(Q_{\mathbf{y}}) = 0$.
  \item If $\dim(Q_{\mathbf{y}}) = n - 1$, let $H_{\mathbf{y}} = \{\mathbf{x} : w^\top \mathbf{x} = c\}$ ($\|w\|_2 = 1$) be its affine hull and $\mathcal{N}_{\mathrm{eq}} := \{\nu \in \mathcal{N} : \nu^\top \mathbf{x} = \beta_{\nu, \mathbf{y}}\;\forall \mathbf{x} \in Q_{\mathbf{y}}\} \subseteq \{+w, -w\}$. By Farkas' Lemma applied to the valid inequality $w^\top \mathbf{x} \ge c$ on $Q_{\mathbf{y}}$, there exist multipliers $\alpha_\nu \ge 0$ with $-w = \sum_{\nu \in \mathcal{N}} \alpha_\nu \nu$ and $\sum_{\nu \in \mathcal{N}} \alpha_\nu \beta_{\nu, \mathbf{y}} \le -c$; evaluating at $\mathbf{x}_0 \in \operatorname{relint}(Q_{\mathbf{y}})$ gives $\sum_{\nu \in \mathcal{N}} \alpha_\nu (\beta_{\nu, \mathbf{y}} - \nu^\top \mathbf{x}_0) \le 0$, forcing $\alpha_\nu = 0$ outside $\mathcal{N}_{\mathrm{eq}}$ and hence $-w \in \mathcal{N}_{\mathrm{eq}} \subseteq \mathcal{N}$ (and symmetrically $+w \in \mathcal{N}$). Every $\mathbf{x} \in \partial K \cap \operatorname{relint}(Q_{\mathbf{y}})$ has unique supporting hyperplane $H_{\mathbf{y}}$ to $K$ (since any supporting hyperplane at $\mathbf{x} \in \operatorname{relint}(Q_{\mathbf{y}})$ contains $Q_{\mathbf{y}}$ and hence $H_{\mathbf{y}}$), placing $\mathbf{x} \in F_{+w}(K) \cup F_{-w}(K)$, while $\mathcal{H}^{n-1}(\partial_{\mathrm{rel}} Q_{\mathbf{y}}) = 0$.
  \item If $\dim(Q_{\mathbf{y}}) = n$, then $\operatorname{int}(Q_{\mathbf{y}}) \subseteq \operatorname{int}(K)$, the $(n - 2)$-skeleton satisfies $\mathcal{H}^{n-1}(\mathrm{Sk}_{n-2}(Q_{\mathbf{y}})) = 0$, and every point $\mathbf{x} \in \partial K$ in the relative interior of a facet of $Q_{\mathbf{y}}$ (with outer unit normal $\nu \in \mathcal{N}$) satisfies $\nu^\top \mathbf{u} \le \nu^\top \mathbf{x}$ on all of $K$ (any supporting hyperplane of $K$ at $\mathbf{x}$ also supports $Q_{\mathbf{y}}$, and inside a facet the unique one is the facet's), hence $\mathbf{x} \in F_\nu(K)$.
\end{itemize}
Taking the countable union over all $\mathbf{y} \in \Z^k$ yields $\mathcal{H}^{n-1}(\partial K \setminus \bigcup_{\nu \in \mathcal{N}} F_\nu(K)) = 0$. Because $\mathcal{N}$ is finite and each exposed face $F_\nu(K)$ is closed, $W := \partial K \setminus \bigcup_{\nu \in \mathcal{N}} F_\nu(K)$ is open in $\partial K$ with $\mathcal{H}^{n-1}(W) = 0$. Since radial projection $\partial K \xrightarrow{\sim} S^{n-1}$ is bi-Lipschitz, every nonempty open subset of $\partial K$ has strictly positive $\mathcal{H}^{n-1}$-measure; hence $W = \emptyset$ and $\partial K = \bigcup_{\nu \in \mathcal{N}} F_\nu(K)$. Put $P_{\mathcal{N}} := \bigcap_{\nu \in \mathcal{N}} \{\mathbf{u} : \nu^\top \mathbf{u} \le h_K(\nu)\} \supseteq K$. If some $\mathbf{u} \in P_{\mathcal{N}} \setminus K$, the ray from $\mathbf{0}$ to $\mathbf{u}$ exits $\partial K$ at $\mathbf{x} = t\mathbf{u} \in F_\nu(K)$ ($0 < t < 1$), forcing $\nu^\top \mathbf{u} = t^{-1}h_K(\nu) > h_K(\nu)$, a contradiction. Therefore $K = P_{\mathcal{N}}$ is a convex polytope with at most $|\mathcal{N}| \le \binom{f}{\lfloor f/2 \rfloor}$ facets.

(b) For $k = 0$ this count-and-cover argument is that of Ben-Tal and Nemirovski~\cite[Proposition~3.1]{BN01}; Part~(a) reduces every $k \ge 0$ to it. By Part~(a), write $K = \{\mathbf{x} : \nu_i^\top \mathbf{x} \le h_i \;(i \in [F])\}$ with $\|\nu_i\|_2 = 1$, $h_i \ge 1$ (from $B_2^n \subseteq K$), and $F \le \binom{f}{\lfloor f/2 \rfloor} < 2^f$. Every $\mathbf{u} \in S^{n-1}$ satisfies $(1 + \varepsilon)\mathbf{u} \notin \operatorname{int}(K)$, so some $\nu_i$ obeys $\nu_i^\top \mathbf{u} \ge \frac{1}{1 + \varepsilon} =: \cos\alpha$ (with $\sin\alpha = \frac{\sqrt{2\varepsilon + \varepsilon^2}}{1 + \varepsilon}$). Substituting $\sin\theta = \sin\alpha\sin\phi$ ($\phi \in [0, \pi/2]$) gives $\theta \le \phi$, hence $\cos\phi / \cos\theta \le 1$ and $d\theta = \sin\alpha\frac{\cos\phi}{\cos\theta}\,d\phi \le \sin\alpha\,d\phi$. Each spherical cap $C(\nu_i, \alpha)$ therefore covers surface-measure fraction
\[
  \frac{\sigma(C(\nu_i, \alpha))}{\sigma(S^{n-1})} \;=\; \frac{\int_0^\alpha \sin^{n-2}\theta\,d\theta}{2\int_0^{\pi/2}\sin^{n-2}\theta\,d\theta} \;\le\; \frac{1}{2}(\sin\alpha)^{n-1}.
\]
Covering $S^{n-1}$ forces $2^f > F \ge 2(\frac{1 + \varepsilon}{\sqrt{2\varepsilon + \varepsilon^2}})^{n-1}$; taking $\log_2$ proves Part~(b).

(c) By Part~(a), after discarding redundant inequalities and rescaling each facet-defining inequality (with $h_i > 0$ since $\mathbf{0} \in \operatorname{int}(B_p^n)$) to $\nu_i^\top \mathbf{x} \le 1$, we obtain $K = \{\mathbf{x} : \nu_i^\top \mathbf{x} \le 1 \;(i \in [F])\}$ with $F < 2^f$ and $\|\nu_i\|_q \le 1$ (from $B_p^n \subseteq K$, with $\nu_i \ne \mathbf{0}$). If $p \ge 2$ ($r = p$), choose support points $\mathbf{v}_i \in \partial B_p^n$ with $\tilde{\nu}_i^\top \mathbf{v}_i = 1$ ($\tilde{\nu}_i := \nu_i / \|\nu_i\|_q$); every $\mathbf{x} \in \partial B_p^n$ has some $i$ with $\|\frac{\mathbf{x} + \mathbf{v}_i}{2}\|_p \ge \tilde{\nu}_i^\top(\frac{\mathbf{x} + \mathbf{v}_i}{2}) \ge 1 - \frac{\varepsilon}{2(1 + \varepsilon)}$. If $1 < p < 2$ ($r = q > 2$), put $\mathbf{v}_i := \nu_i \in B_q^n$: for every $\mathbf{x} \in \partial B_q^n$ with dual $\mathbf{w} \in \partial B_p^n$ ($\mathbf{x}^\top \mathbf{w} = 1$), some $i$ obeys $\mathbf{v}_i^\top \mathbf{w} \ge \frac{1}{1 + \varepsilon}$, giving $\|\frac{\mathbf{x} + \mathbf{v}_i}{2}\|_q \ge 1 - \frac{\varepsilon}{2(1 + \varepsilon)}$. By Clarkson's inequality~\cite{Cla36} ($\|\frac{\mathbf{u} + \mathbf{v}}{2}\|_r^r + \|\frac{\mathbf{u} - \mathbf{v}}{2}\|_r^r \le \frac{\|\mathbf{u}\|_r^r + \|\mathbf{v}\|_r^r}{2}$ for $r \ge 2$) and Bernoulli's inequality, $\|\frac{\mathbf{x} - \mathbf{v}_i}{2}\|_r^r \le \frac{r\varepsilon}{2(1 + \varepsilon)}$, so $\|\mathbf{x} - \mathbf{v}_i\|_r \le R := 2(\frac{r\varepsilon}{2(1 + \varepsilon)})^{1/r} \le \frac{1}{2}$ (using $\varepsilon \le \frac{2}{r\cdot 4^r}$). Thus the shell $B_r^n \setminus (1 - R)B_r^n$ is covered by $\bigcup_{i=1}^F (\mathbf{v}_i + 2R B_r^n)$, giving $F(2R)^n \ge 1 - (1 - R)^n \ge R$, so $2^f > F \ge 2^{-(2n - 1)}(\frac{2(1 + \varepsilon)}{r\varepsilon})^{(n - 1)/r}$. Taking $\log_2$ proves Part~(c) (for $p \ne 2$, the uniform Clarkson exponent $(n - 1)/r$ is non-tight relative to the curvature exponent $(n - 1)/2$).
\end{proof}

\section{Discussion and Open Directions}\label{sec:discussion}

Theorems~\ref{thm:four-way-mip} and~\ref{thm:miplp-collapse} strictly separate all four unbounded-integer conic MIP classes on compact convex bodies and bound the direct $\mathrm{MIP\text{-}LP}$ facet count via Sperner's theorem. Beyond these bounds lie the outer convex-hull and quantitative approximation directions:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt,topsep=2pt]
  \item \emph{Outer convex hulls $\operatorname{conv}(\mathrm{MIP\text{-}LP}_{B=\infty})$:} Theorem~\ref{thm:miplp-collapse} governs \emph{direct} unbounded-integer $\mathrm{MIP\text{-}LP}$ representations where $\bigcup_{\mathbf{y}} Q_{\mathbf{y}}$ is itself convex. With the outer convex hull $\operatorname{conv}(\bigcup_{\mathbf{y}} Q_{\mathbf{y}})$, integer variables can shrink formulations dramatically: matching, cut, and traveling-salesman polytopes admit polynomial-size mixed-integer formulations despite exponential linear extension complexity~\cite{CWZ18}, and discrete fiber hulls can have unboundedly many facets even for fixed $f$. Whether $\operatorname{conv}(\mathrm{MIP\text{-}LP}_{B=\infty})$ can beat order $n\log(1/\varepsilon)$ on $B_2^n$ or $B_p^n$ in general dimension remains open.
  \item \emph{Quantitative $\mathrm{MIP\text{-}SOCP}_{B=\infty}$ and $\mathrm{MIP\text{-}PSD}_{B=\infty}$ approximation bounds:} Theorem~\ref{thm:four-way-mip}(a) rules out exact $\mathrm{MIP\text{-}SOCP}_{B=\infty}$ representation of $\mathcal{S}_3$ and exact $\mathrm{MIP\text{-}PSD}_{B=\infty}$ representation of $K_{\exp}$, while Theorem~\ref{thm:four-way-mip}(b) gives asymptotically tight integer-variable lower bounds on $S^{n-1}$. Establishing quantitative trade-offs among integer-variable count $k$, cone dimension, and Hausdorff error $\varepsilon$ for approximating $\mathcal{S}_3$ in $\mathrm{MIP\text{-}SOCP}_{B=\infty}$ or $K_{\exp}$ in $\mathrm{MIP\text{-}PSD}_{B=\infty}$ remains an inviting next step.
\end{itemize}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}